\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,graphicx,booktabs,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={All 97 Chaos Tiles duos in a single 66-tile arrangement},
pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},pdfsubject={A certified construction for Ed Pegg Jr.'s Chaos Tiles problem},
pdfkeywords={pentagons, tilings, exact computation, Chaos Tiles, combinatorial geometry}}
\newtheorem{theorem}{Theorem}[section]
\title[All 97 Chaos Tiles duos]{All 97 Chaos Tiles duos in a single 66-tile arrangement}
\author[W. Howe]{Will Howe}
\author[G. Huffman]{Grant Huffman}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\author[L. Kruer]{Liam Kruer}
\date{November 19, 2026}
\subjclass[2020]{52C20, 05B45}
\keywords{pentagonal tilings, exact constructions, edge contacts}
\thanks{The authors acknowledge assistance from OpenAI Codex in mathematical exploration, checking, and manuscript preparation.}
\begin{document}
\begin{abstract}
Ed Pegg Jr.\ asks whether 50 Veks and 40 Kays suffice to realize all 97 legal
two-tile contacts in one connected arrangement. We exhibit such an arrangement
using 35 Veks and 31 Kays. A numbered diagram, assembly instructions and
a certificate identifying each of the 97 contacts specify the construction.
\end{abstract}
\maketitle
\section{A connected arrangement}
\begin{theorem}
There is a legal sequence of 66 placements of Chaos Tiles that realizes all
97 duos in Pegg's illustrated catalogue. Its 35 Veks and 31 Kays determine
104 unordered pairs of tiles sharing at least one complete side.
\end{theorem}
The construction gives an upper bound of 66 on the minimum total.
Mike Hirschhorn discovered the Vek. Ed Pegg Jr.\ described its companion
pentagon, the Kay, and published the challenge, rules, and catalogue
\cite{prize,rules,duos,history}. Tile numbers indicate the order of placement.
\begin{center}
\includegraphics[width=.97\linewidth,height=.45\textheight,keepaspectratio]{chaos-assembly-figure.pdf}

\small Figure 1. The Veks are blue and the Kays are gold.
\end{center}
\newpage
\section{Exact assembly}
Give every edge unit length. Number the vertices from 0 to 4 in the order of
the following interior angles. Edge $j$ runs from vertex $j$ to vertex $j+1$
with indices taken modulo 5.
\[
\begin{array}{c|rrrrr}
 &0&1&2&3&4\\ \hline
 V&80^\circ&160^\circ&60^\circ&140^\circ&100^\circ\\
 K&40^\circ&200^\circ&60^\circ&100^\circ&140^\circ
\end{array}
\]
The sign $+$ means that the vertices run counterclockwise, and $-$ means
clockwise. Start tile 1 with vertex 0 at the origin and edge 0 pointing
right. In each subsequent row, place edge $v$ of the new tile onto edge
$u$ of the indicated parent. The directed edges point in opposite directions
when the signs agree and in the same direction when the signs differ.
These data determine all vertices exactly.

\begin{center}
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{rcrrr@{\hspace{15pt}}rcrrr@{\hspace{15pt}}rcrrr}
\toprule
No.&Tile&Parent&$u$&$v$&No.&Tile&Parent&$u$&$v$&No.&Tile&Parent&$u$&$v$\\
\midrule
1&V$+$&--&--&-- & 23&V$-$&17&4&0 & 45&V$+$&44&2&2 \\
2&K$-$&1&0&3 & 24&K$-$&16&2&2 & 46&V$+$&23&3&4 \\
3&V$-$&1&1&2 & 25&K$+$&9&2&1 & 47&K$+$&35&0&2 \\
4&V$+$&2&0&1 & 26&V$-$&16&3&0 & 48&K$+$&42&4&2 \\
5&K$+$&3&4&0 & 27&K$+$&24&0&2 & 49&K$+$&23&4&4 \\
6&V$+$&2&1&4 & 28&V$-$&27&0&0 & 50&K$+$&48&3&4 \\
7&V$+$&1&2&0 & 29&K$+$&13&0&3 & 51&V$+$&32&0&1 \\
8&K$-$&1&3&4 & 30&K$+$&13&1&1 & 52&K$-$&35&1&2 \\
9&V$-$&7&3&0 & 31&K$+$&12&2&4 & 53&V$-$&14&4&3 \\
10&V$-$&7&2&2 & 32&V$+$&30&3&3 & 54&V$+$&43&4&1 \\
11&K$-$&4&3&0 & 33&V$+$&26&3&0 & 55&V$+$&51&4&2 \\
12&K$+$&6&2&0 & 34&K$-$&26&4&2 & 56&K$+$&50&2&3 \\
13&K$+$&6&1&3 & 35&V$-$&21&0&2 & 57&K$+$&51&3&2 \\
14&K$-$&5&3&1 & 36&K$+$&24&4&0 & 58&K$+$&56&1&4 \\
15&V$-$&6&0&1 & 37&V$+$&25&3&4 & 59&V$+$&39&4&0 \\
16&V$-$&9&3&1 & 38&V$+$&36&3&2 & 60&K$-$&57&4&3 \\
17&K$+$&2&2&2 & 39&V$-$&37&2&3 & 61&V$-$&54&3&3 \\
18&V$+$&15&4&4 & 40&V$-$&28&3&0 & 62&V$-$&61&0&0 \\
19&V$-$&5&4&1 & 41&K$+$&38&3&1 & 63&V$-$&19&4&4 \\
20&K$-$&10&0&1 & 42&K$-$&38&4&2 & 64&K$+$&48&4&4 \\
21&V$+$&16&4&2 & 43&V$+$&28&4&2 & 65&K$-$&44&3&3 \\
22&V$-$&19&3&4 & 44&V$+$&18&2&1 & 66&K$+$&64&3&3 \\
\bottomrule
\end{tabular}
\end{center}

\smallskip
\noindent\textit{Exact checks.} With $z=e^{i\pi/9}$, the eighteen directed
unit edges are $z^j$ for $0\le j<18$. All endpoints belong to
$\mathbb Z[z]$, where $z^6-z^3+1=0$. Orientation and intersection tests
reduce to signs in the real field generated by $s=2\cos(\pi/9)$. The
minimal polynomial is $s^3-3s-1$, with a unique root in $(1,2)$, so rational
bisection determines the sign of every nonzero reduced polynomial. We used
these tests on all pairs of tiles. At shared vertices we also checked the
occupied sectors, in steps of $20^\circ$, after each placement.
\newpage
\section{Witnesses for the 97 published duos}
Read Pegg's sheet from left to right, then top to bottom. The first eight rows
have eleven drawings apiece, and the ninth has nine. The entries below are
tile numbers from Figure~1. Each pair reproduces the indicated drawing up to a
rigid motion or reflection.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{rr@{\hspace{19pt}}rr@{\hspace{19pt}}rr@{\hspace{19pt}}rr}
\toprule
Duo&Tiles&Duo&Tiles&Duo&Tiles&Duo&Tiles\\
\midrule
1&3, 7 & 26&30, 31 & 51&24, 26 & 76&2, 3 \\
2&1, 3 & 27&41, 42 & 52&3, 5 & 77&20, 21 \\
3&51, 55 & 28&24, 25 & 53&6, 13 & 78&21, 22 \\
4&48, 50 & 29&38, 41 & 54&30, 32 & 79&23, 46 \\
5&5, 14 & 30&2, 4 & 55&35, 47 & 80&15, 18 \\
6&13, 29 & 31&13, 15 & 56&1, 7 & 81&18, 23 \\
7&10, 20 & 32&1, 8 & 57&9, 16 & 82&11, 12 \\
8&25, 37 & 33&40, 41 & 58&37, 39 & 83&5, 11 \\
9&27, 33 & 34&61, 62 & 59&16, 21 & 84&9, 25 \\
10&17, 23 & 35&43, 54 & 60&57, 60 & 85&26, 27 \\
11&26, 34 & 36&9, 10 & 61&11, 14 & 86&7, 8 \\
12&21, 35 & 37&13, 30 & 62&2, 6 & 87&5, 19 \\
13&39, 59 & 38&12, 31 & 63&17, 18 & 88&14, 19 \\
14&44, 45 & 39&29, 30 & 64&36, 38 & 89&54, 61 \\
15&56, 58 & 40&4, 5 & 65&19, 20 & 90&7, 10 \\
16&50, 56 & 41&27, 28 & 66&38, 42 & 91&3, 4 \\
17&42, 48 & 42&20, 22 & 67&32, 51 & 92&47, 52 \\
18&6, 12 & 43&23, 49 & 68&37, 38 & 93&2, 17 \\
19&34, 35 & 44&36, 40 & 69&6, 15 & 94&33, 34 \\
20&14, 53 & 45&16, 26 & 70&10, 16 & 95&1, 2 \\
21&8, 9 & 46&4, 6 & 71&64, 66 & 96&36, 37 \\
22&51, 57 & 47&19, 63 & 72&24, 27 & 97&16, 24 \\
23&18, 44 & 48&12, 13 & 73&15, 17 & & \\
24&7, 9 & 49&48, 64 & 74&4, 11 & & \\
25&33, 43 & 50&24, 36 & 75&44, 65 & & \\
\bottomrule
\end{tabular}
\end{center}

\smallskip
\noindent\textit{Coverage check.} Fix one tile. For each choice of two
edge labels and relative handedness, attach the second tile along the
selected edge. Discard interior overlaps and $20^\circ$ gaps, and identify
congruent pairs, allowing reflections. If the same two tiles share two edges,
their union contributes one duo. This enumeration gives 97 types. The
construction contains every one. To index the table we matched the two
pentagon outlines in each published drawing to their ordered angle lists.
The drawing-to-type correspondence is one-to-one.
\newpage

\section{Verification of the theorem}
\begin{proof}
For each numbered placement in Section~2 the parent has a lower number, so
the full-edge attachment builds a connected arrangement. The table uses
35 convex and 31 concave pieces. For the geometry, put
$z=\exp(\pi i/9)$. Each directed side is a power of $z$ and every vertex
lies in $\mathbb Z[z]$. Write its coordinates in the basis
$1,z,\ldots,z^5$, reducing by $z^6=z^3-1$. This represents point equality
by six integer comparisons.

For a directed edge and a test point, rotate the edge onto the positive real
axis. The sign of the imaginary coordinate of the resulting displacement
determines its side of the supporting line. Dividing by the positive
$\sin(\pi/9)$ gives a polynomial in $s=2\cos(\pi/9)$ by the sine recurrence.
Reduce modulo $s^3-3s-1$. Zero is then exact. For a nonzero polynomial,
rational bisection in $(1,2)$ eventually separates its value from zero.
The corresponding cosine recurrence gives the same procedure for projections
along an edge.

For every pair of polygons the checker excludes proper edge crossings,
vertices strictly inside the other polygon, vertices in the interior of a
side, and overlapping angular sectors at coincident vertices. These tests
exhaust interior intersections of two simple polygons here. Collinear
overlaps of distinct unit sides either put an endpoint strictly inside
another side or make the two sides identical. At each assembly step the
occupied sectors at a vertex form a subset of the 18 sectors of
$20^\circ$. A vacant sector with occupied sectors on both sides would give a
forbidden gap. The test finds none.

An adjoining pair is identified by the labels of its common sides and by
whether the two pieces have the same handedness. The five interior angles
of each tile are distinct. An edge choice together with relative handedness
therefore fixes the second tile when the first is fixed, up to a common
isometry. Collecting all common edges into a single signature also counts a
pair sharing two sides once. The legal signature counts are 30 Vek--Vek,
44 Vek--Kay, and 23 Kay--Kay. The 97 witnesses in Section~3 give different
signatures. Thus every signature occurs. Across the entire assembly 104
unordered pairs share at least one edge.
\end{proof}

The supplementary file \texttt{verify\_chaos\_tiles.py} includes the placements,
the catalogue signatures in sheet order, and the contact witnesses. Run it
with Python~3.\begin{quote}\texttt{python verify\_chaos\_tiles.py}\end{quote}
Codex computed the
arrangement, implemented the checker, and prepared the figure.


\begin{thebibliography}{4}
\bibitem{prize} E. Pegg Jr., \href{https://mathpuzzle.com/prizes.html}{\textit{The Prize Page}}, Chaos Tiles challenge.
\bibitem{rules} E. Pegg Jr., \href{https://mathpuzzle.com/ctrules.html}{\textit{Chaos Tiles rules}}.
\bibitem{duos} E. Pegg Jr., \href{https://www.mathpuzzle.com/CTcombos.GIF}{\textit{The 97 Chaos Tiles two-tile combinations}}, illustrated catalogue.
\bibitem{history} E. Pegg Jr., \href{https://mathpuzzle.com/chaotile.html}{\textit{Chaos Tiles}}, account of the two pentagons and their discovery.
\end{thebibliography}
\end{document}